\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,microtype,indentfirst,needspace}
\usepackage[paper=a4paper,textwidth=15cm,textheight=23.6cm,centering]{geometry}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=blue,
citecolor=blue,urlcolor=blue,linktoc=all]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}

\newcommand{\E}{\mathbb E}

\newcommand{\N}{\mathbb N}
\newcommand{\Rig}{\mathcal R}
\newcommand{\IP}{\mathcal I}
\newcommand{\Seq}{\mathcal S}
\newcommand{\PiC}{\boldsymbol{\Pi}^0_3}
\newcommand{\SigC}{\boldsymbol{\Sigma}^0_3}
\newcommand{\hdim}{\dim_{\mathrm H}}
\newcommand{\pdim}{\dim_{\mathrm P}}

\newcommand{\Kaz}{\operatorname{Kaz}}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={Finite sums and the complexity of IP-rigidity},pdfauthor={Ziming Wang}}
\title{Finite sums and the complexity of IP-rigidity}
\makeatletter
\renewcommand{\@maketitle}{%
\begin{center}
\begin{minipage}{14cm}\centering
{\Large\bfseries\@title\par}
\end{minipage}\par
\medskip
{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
\end{center}}
\makeatother
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
A strictly increasing sequence of positive integers admits a nontrivial weakly
mixing IP-rigid realization exactly when its finite sums, together with $1$,
form a non-Kazhdan set in $\mathbb Z$. This gives finite trigonometric tests
with countable quantifiers for the question of Bergelson, del Junco,
Lema\'nczyk and Rosenblatt~\cite{BJLR} in Remark~3.55 of their March 2011
manuscript. The class of IP-rigidity sequences is $\boldsymbol{\Pi}^0_3$-complete
even on a compact lacunary family with identical summability groups for every
exponent and identical ordinary rigidity measures. In the full space,
ordinary rigidity without IP-rigidity is complete for differences of two
$\boldsymbol{\Pi}^0_3$ sets. One sequence of blocks gives the maximal
IP-rigid projection for each prescribed spectral type.
\end{abstract}
\begingroup
\small
\linespread{0.94}\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}

Suppose that a measure preserving transformation returns strongly to the
identity at times $b_1<b_2<\cdots$. Does the same sequence of times
allow such a return uniformly over all finite sums from a sufficiently
late tail? The distinction concerns how errors accumulate. A small error
in each term may persist in a sum with a large number of terms.

For a strictly increasing sequence $b=(b_j)_{j\ge1}$ of positive integers
and $m\ge1$, define
$$
 Q_m=Q_m(b)=\left\{b_F=\sum_{j\in F} b_j:
     \varnothing\ne F\subset\{m,m+1,\ldots\},\ |F|<\infty\right\}.
$$
Let $U$ be the Koopman operator of an invertible probability preserving
transformation on a standard probability space. Ordinary rigidity along
$b$ means that $U^{b_j}$ tends strongly to the identity. IP-rigidity
along $b$ means that for every $v\in L^2$,
\begin{equation}\label{eq:ip}
             \lim_{m\to\infty}\sup_{q\in Q_m}\|U^qv-v\|_2=0.
\end{equation}
Every rigid transformation is IP-rigid along a subsequence. In fact,
given a countable dense set $(v_i)$, choose increasing indices $j_k$
so that $\|U^{b_{j_k}}v_i-v_i\|_2\le2^{-k}$ for $i\le k$.
The error on any sum from the $m$th tail is at most
$\sum_{k\ge m}2^{-k}$ for each $i\le m$, by unitarity and the triangle
inequality. Density then gives \eqref{eq:ip} for the chosen subsequence.

We keep every term of $b$ and allow the realizing transformation to vary.
Let $\Seq$ be the space of strictly increasing positive integer sequences
with the topology of coordinatewise convergence. Write $\Rig$ and $\IP$
for the subsets admitting, respectively, an ordinarily rigid and an
IP-rigid realization by some nontrivial weakly mixing transformation.
In particular $\IP\subseteq\Rig$, and $b\in\Rig\setminus\IP$ means that
no nontrivial weakly mixing transformation is IP-rigid along the given
sequence.

Bergelson, del Junco, Lema\'nczyk and Rosenblatt~\cite{BJLR} raised the
characterization problem in the first sentence of Remark~3.55 of their
March 2011 manuscript. The same passage is Remark~3.51 of the June
version. We address the weakly mixing realization problem just defined.
The accompanying question about continued fractions has an arithmetic
answer in Aaronson, Hosseini and Lema\'nczyk~\cite{AHL}. For principal
denominators, after dropping an initial repetition if necessary, membership
in $\IP$ is equivalent to $\limsup_j b_{j+1}/b_j=\infty$.
The analysis of the general sequence requires no divisibility or recurrence
assumption on its terms.
Write $\|x\|$ for distance to zero in $\T=\R/\Z$. One way to approach the
general question is to study the groups
$$
 G_p(b)=\left\{x\in\T:\sum_{j\ge1}\|b_jx\|^p<\infty\right\}
 \quad(0<p<\infty),\quad
 G_\infty(b)=\{x\in\T:\|b_jx\|\to0\}.
$$
The pointwise IP returns are exactly the angles of $G_1(b)$.
Aaronson, Hosseini and Lema\'nczyk \cite{AHL} showed that uncountability
of $G_1(b)$ suffices for $b\in\IP$ and uncountability of $G_2(b)$ is
necessary. Grivaux \cite[Theorem~1.5]{Gri} exhibited a sequence with
uncountable $G_2(b)$ admitting no continuous IP-Dirichlet probability.
We ask how much the situation changes if one knows \emph{all} the
subgroups $G_p(b)$ as actual subsets of the circle, together with every
ordinary rigidity measure. Even then the IP condition retains its full
third-level Borel complexity.

We will use the spectral characterization in \cite{BJLR,AHL}.
A weakly mixing IP-rigid realization exists if and only if some continuous
probability is IP-Dirichlet along $b$. The introduction of \cite{AHL}
already connects IP-rigid factors with a positive lower bound for the
modulus of Fourier coefficients on a tail of the finite sums. We prove
the version with an existentially quantified continuous probability in
Proposition~\ref{pr:fourier}. It is important that one can choose this
measure. The argument never requires such a lower bound for every
representative of a maximal spectral type.

The characterization of generating Kazhdan sets by continuous measures
is due to earlier work recalled in \cite{BG,BGM}. The Borel classification
of ordinary rigidity is given in \cite[Proposition~4.10]{BGM}.
For the IP problem we need an additional step. With a prescribed
dominating measure, we find one sequence of blocks that detects all the
IP-Dirichlet measures absolutely continuous with respect to it. This
gives both a spectral projection and a way to pass from Fourier lower
bounds to a test on the integers alone.
\subsection{Main results}

A set $Q\subset\Z$ is a Kazhdan set if there exists $\epsilon>0$ such that
every unitary operator $V$ admitting a unit vector $v$ with
$\sup_{q\in Q}\|V^qv-v\|<\epsilon$ has a nonzero fixed vector.
Set $Q=Q_1(b)\cup\{1\}$. For an integer $l\ge3$ and a finitely supported
rational probability $w$ on $Q$ define
$$
 M_l(w)=\min_{\|x\|\ge1/l}\sum_{q\in Q}w_q(1-\cos(2\pi qx)).
$$

\begin{theorem}\label{th:criterion}
For $b\in\Seq$ the following are equivalent.
\begin{enumerate}
\item $b\notin\IP$.
\item $Q$ is a Kazhdan set in $\Z$.
\item There is an integer $d\ge1$ such that for every integer $l\ge3$
there is a finitely supported rational probability $w$ on $Q$ with
$M_l(w)>1/d$.
\end{enumerate}
The equivalences remain true with $Q_m(b)\cup\{1\}$ in place of $Q$ for
any fixed $m$.
\end{theorem}

For an ordinarily rigid $b$, condition (iii) is the obstruction to
IP-rigidity. The same $d$ must work at every cutoff $l$, while the
probability $w$ can change with $l$. Each individual inequality uses
only finitely many entries of $b$. For fixed $l,w$ one can decide the inequality by
minimizing a polynomial in $\cos(2\pi x)$ on $[-1,\cos(2\pi/l)]$, an interval
with algebraic endpoints. Adjoining $1$ is essential in general. For example,
all sums for $b_j=2j$ fix the character at $1/2$. The sets $Q_m$
contain every $2j$ with $j\ge m$. For a continuous probability the
Ces\`aro averages of the Fourier coefficients at $2j$ tend to zero, by
integrating the geometric sum and using that $\{0,1/2\}$ is null.
Thus no such probability has IP returns along this sequence.

Recall that $\PiC$ consists of countable intersections of countable unions
of closed sets, and $\SigC$ consists of their complements. We use
$D_2(\PiC)$ for the differences $A\setminus B$ with $A,B\in\PiC$.
Completeness means membership in the indicated class together with
hardness under continuous reductions from Baire space $\N^\N$
\cite{Kec}. When a subspace is specified, the classes refer to its
relative topology.

\begin{theorem}\label{th:fixed}
For every $\lambda>1$ there is a compact family $\mathcal K\subset\Rig$
with $b_1=1$ and $b_{j+1}>\lambda b_j$ throughout $\mathcal K$ such that
$\IP\cap\mathcal K$ is $\PiC$-complete in $\mathcal K$. The family has the
following properties.
\begin{enumerate}
\item For every topological group and every element $g$ of that group,
the truth of $g^{b_j}\to 1$ is independent of $b\in\mathcal K$.
In particular, all sequences in $\mathcal K$ have the same ordinary
rigidity measures.
\item There is a Cantor set $E\subset\T$ of Hausdorff dimension one such
that for each $b\in\mathcal K$, $\|b_jx\|\to0$ uniformly for $x\in E$.
\item For every $0<p\le\infty$ the group $G_p(b)$ is independent of
$b\in\mathcal K$. For $0<p\le1$ it is $\Z[1/2]/\Z$. For $1<p\le\infty$,
$$
       \hdim G_p(b)=\pdim G_p(b)=1-1/p,
       \quad 1/\infty=0,
$$
where $\dim_{\mathrm P}$ denotes packing dimension.
\end{enumerate}
Consequently $\IP$ is $\PiC$-complete in $\Seq$, and $\Rig\setminus\IP$
is $\SigC$-complete relative to $\Rig$.
\end{theorem}

\begin{theorem}\label{th:joint}
In $\Seq$ the set $\Rig\setminus\IP$ is $D_2(\PiC)$-complete.
For any $\lambda>1$ the same conclusion holds in a compact subspace
of sequences with $b_1=1$ and $b_{j+1}>\lambda b_j$. All members of this
subspace that belong to $\Rig$ satisfy the uniform convergence in
Theorem~\ref{th:fixed}\textup{(ii)} on the same set $E$.
\end{theorem}

In the first construction we start with a list that can contain repeated
integers. An additional copy of a late term imposes no new condition on
ordinary convergence. Taking many copies, however, makes an entire interval
of multiples available in a single finite sum. We use one parameter to
decide when to add the copies. A separate lifting argument replaces the
list by a lacunary sequence without changing any of the tests.

For Theorem~\ref{th:joint} a second parameter controls ordinary rigidity.
Its additional tests have to be placed far enough apart that a sequence
admitting both types of return survives their insertion. The two roles
are independent. In particular, the common $G_p$ conclusion of
Theorem~\ref{th:fixed} is specific to the first compact family.
Proposition~\ref{pr:boundary} describes what changes in the second one.

\subsection{Organization}
Section~\ref{sec:block} constructs a spectral projection and proves a
Wiener formula along blocks. Section~\ref{sec:test} proves
Theorem~\ref{th:criterion} and treats the ergodic version of the question.
Sections~\ref{sec:code} and~\ref{sec:groups} prove Theorem~\ref{th:fixed}.
Section~\ref{sec:joint} proves Theorem~\ref{th:joint}.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item Set $\N=\{1,2,\ldots\}$ and $e(x)=\exp(2\pi i x)$. Measures on
$\T$ are finite Borel measures. Continuous means atomless. Write
$\widehat\mu(n)=\int e(nx)\,d\mu(x)$ and
$\widetilde\mu(A)=\overline{\mu(-A)}$.
\item A positive measure $\nu$ is IP-Dirichlet along $b$ if
$$
     \lim_{m\to\infty}\sup_{q\in Q_m}\|e(q\,\cdot)-1\|_{L^2(\nu)}=0.
$$
For probabilities this is equivalent to $\widehat\nu(b_F)\to1$ as
$\min F\to\infty$. We call $\nu$ an ordinary rigidity measure if
the convergence in $L^2(\nu)$ holds for the singletons alone.
Ordinary rigidity in $\Rig$ also has a spectral characterization by the
existence of a continuous probability \cite{BJLR,BGM}.
\item In averages we set $b_\varnothing=0$. A finite sum uses distinct
indices. Two different index sets may represent the same integer.
\end{itemize}
\section{A block formula for the IP-rigid projection}\label{sec:block}
\subsection{Selecting a single sequence of blocks}

A block sequence of $b$ is a sequence $c_j=b_{F_j}$ where
$F_j$ is finite and nonempty and $\max F_j<\min F_{j+1}$.
No condition of consecutiveness is imposed. Put
$$
 H(c)=\left\{x:\sum_j\|c_jx\|^2<\infty\right\},\quad
 A_{m,r}(x)=\prod_{j=m}^{m+r-1}\frac{1+e(c_jx)}2 .
$$
The set $H(c)$ is a Borel subgroup by the triangle inequality and the
partial sum test for convergence. For any choice of blocks, the cosine
product in the proof of Grivaux's concentration theorem \cite{Gri} detects
the complement of $H(c)$. A priori this only gives a necessary condition.
We select the blocks after fixing a measure $\tau$, so that the same
group gives a sufficient condition for every positive $\nu\ll\tau$.

\begin{theorem}\label{th:block}
For each positive measure $\tau$ there exists a block sequence $c$ of $b$
such that, with $H=H(c)$, every positive measure $\nu\ll\tau$ satisfies
\begin{equation}\label{eq:support}
 \nu\text{ is IP-Dirichlet along }b\quad\Longleftrightarrow\quad
 \nu(\T\setminus H)=0.
\end{equation}
For all such $\nu$ one has
\begin{equation}\label{eq:projection}
 \lim_{m\to\infty}\lim_{r\to\infty} A_{m,r}=\ind_H
                         \quad\text{in }L^2(\nu).
\end{equation}
Moreover,
\begin{equation}\label{eq:min}
 \tau(H)=\min_{c'}\tau(H(c'))=
 \lim_{m\to\infty}\inf_{w}
       \int\left|\sum_{q\in Q_m}w_q e(qx)\right|^2\,d\tau(x),
\end{equation}
where $c'$ ranges over all block sequences of $b$ and $w$ ranges over the
finitely supported rational probabilities on $Q_m$.
\end{theorem}

\begin{proof}
Write $D(c')=\T\setminus H(c')$. Given countably many block sequences
$c^{(i)}$, we construct one whose divergence set contains their union
modulo a $\tau$-null set. Visit every $i$ infinitely often. At step $h$,
start in the selected sequence beyond all original indices used so far.
Take a finite stretch of its blocks so long that
$$
 \tau\left(\left\{x\in D(c^{(i)}):
          \sum_{j\ \mathrm{in\ the\ stretch}}\|c^{(i)}_jx\|^2<1
               \right\}\right)<2^{-h}.
$$
For each fixed starting index the exceptional sets decrease to the
empty set as the stretch grows, because the series diverges on $D(c^{(i)})$.
Finiteness of $\tau$ permits the stated choice. The stretches concatenate
to a block sequence $c$. By the first Borel--Cantelli lemma, almost every
point lies in only finitely many exceptional sets. At such a point of
$D(c^{(i)})$, infinitely many disjoint stretches contribute at least one.
Hence $\bigcup_i D(c^{(i)})\subseteq D(c)$ modulo $\tau$.

Apply this construction to sequences approaching the supremum of
$\tau(D(c'))$. The resulting $c$ attains the supremum. For any other $c'$ the same
construction applied to $c,c'$ produces a sequence $c''$ with
$$
 \tau(D(c))\ge\tau(D(c''))\ge\tau(D(c)\cup D(c'))\ge\tau(D(c)).
$$
Thus $\tau(H(c)\setminus H(c'))=0$ for each $c'$. The exceptional set
may depend on $c'$, and we never take an uncountable union of these sets.

If $\nu\ll\tau$ is concentrated on $H=H(c)$, then
$\|c'_jx\|\to0$ for $\nu$-almost every $x$ for each fixed $c'$.
Dominated convergence gives $e(c'_j\,\cdot)\to1$ in $L^2(\nu)$.
If IP convergence along $b$ failed, we could recursively choose bad finite
sets beyond the last index already used. Their sums would form a block
sequence contradicting this convergence.

Conversely $|A_{m,r}|$ tends to zero on $H^c$ for each fixed $m$, since
$|\cos(\pi t)|\le\exp(-2\|t\|^2)$. The expansion of $A_{m,r}$ is an average
of characters indexed by unions of the blocks, including the empty union.
For every IP-Dirichlet measure $\nu$ it follows that
$\sup_r\|A_{m,r}-1\|_{L^2(\nu)}\to0$ as $m\to\infty$.
For each fixed $m$, Fatou's lemma gives
$$
 \nu(H^c)\le\liminf_{r\to\infty}\|A_{m,r}-1\|_{L^2(\nu)}^2 .
$$
Taking $m\to\infty$ proves the remaining implication of \eqref{eq:support}.

On $H^c$ the inner limit in \eqref{eq:projection} follows by domination.
On $H$, the measure $\nu|_H$ is IP-Dirichlet by \eqref{eq:support}.
For $s\ge1$ the inequality
$$
      |A_{m,r+s}-A_{m,r}|\le |A_{m+r,s}-1|
$$
gives the Cauchy property on $H$, and the uniform estimate just proved gives
the outer limit.

Finally every tail convex combination in \eqref{eq:min} tends uniformly in
the choice of weights to $1$ in $L^2(\tau|_H)$. This gives the lower bound.
For the upper bound, fix $m$ and choose $k$ with $\min F_k\ge m$.
Keep $k$ fixed while letting $r$ tend to infinity in $A_{k,r}$. Its squared norm over $H$ is at most $\tau(H)$, and its squared
norm over $H^c$ tends to zero as $r\to\infty$. Removing the empty term
of weight $2^{-r}$ and renormalizing changes the norm by $o(1)$.
The other weights are rational and their frequencies belong to $Q_m$.
\end{proof}

For a unitary $U$ on a separable Hilbert space, take $\tau$ of maximal
spectral type and write $E_U$ for the spectral resolution. Applying
\eqref{eq:support} to vector spectral measures shows that $E_U(H)$
projects onto the vectors satisfying \eqref{eq:ip}. In particular,
\begin{equation}\label{eq:strong}
 E_U(H)=\mathop{\mathrm{s\!-\!lim}}_{m\to\infty}
        \mathop{\mathrm{s\!-\!lim}}_{r\to\infty}
        \prod_{j=m}^{m+r-1}\frac{I+U^{c_j}}2 .
\end{equation}
Indeed the spectral theorem converts the squared error at a vector $v$
into the squared $L^2$ error for its spectral measure, which is absolutely
continuous with respect to $\tau$. For each fixed $m$ the Cauchy property
above gives strong convergence on every vector. The outer limit is
$E_U(H)$ by \eqref{eq:projection}. The blocks are selected for the
spectral type, with no further selection for individual vectors.

\subsection{A Wiener formula and compact orbits}

\begin{corollary}\label{cor:wiener}
For any countable family of complex measures $\mu$ there is one block
sequence $c$ such that, with $H=H(c)$ and $J=[m,m+r)\cap\N$,
\begin{equation}\label{eq:wiener}
 \lim_{m\to\infty}\lim_{r\to\infty}
 2^{-r}\sum_{I\subset J}|\widehat\mu(a+c_I)|^2
    =\sum_{C\in\T/H}\left|\int_C e(ax)\,d\mu(x)\right|^2
\end{equation}
for each measure in the family. Both limits are uniform in $a\in\Z$ for
each fixed measure. Replacing the summands on the left by
$\widehat\mu(a+c_I)$ gives $\int_H e(ax)\,d\mu(x)$ on the right.
\end{corollary}

\begin{proof}
Take a finite positive measure $\tau$ dominating all $|\mu|$ and
$|\mu|*\widetilde{|\mu|}$ in the sense of absolute continuity, by summing
suitably scaled copies. Apply Theorem~\ref{th:block}. The linear formula
follows by integrating $e(ax)A_{m,r}(x)$, with the error controlled by its
unmodulated $L^1(|\mu|)$ bound. For the square use the linear argument with
$\mu*\widetilde\mu$, whose variation is bounded by
$|\mu|*\widetilde{|\mu|}$. The resulting integral is
$$
 \iint\ind_H(x-y)e(a(x-y))\,d\mu(x)\,d\overline\mu(y).
$$
For fixed $y$ the inner integral vanishes if $|\mu|(y+H)=0$.
There are only countably many cosets of positive variation, since they
are disjoint Borel sets and $|\mu|$ is finite. On each such coset $C$ the
integral over $C\times C$ factors into the product of a number and its
conjugate. Their sum is absolutely convergent, bounded by
$\sum_C|\mu|(C)^2\le|\mu|(\T)^2$. This gives \eqref{eq:wiener}.
\end{proof}

We next compare the projection in \eqref{eq:strong} with compactness of
the entire finite-sum orbit. In general these yield different spaces.
A scalar unitary always has relatively compact orbits, whereas the scalar $-1$ fails
\eqref{eq:ip} along the odd integers.

\begin{proposition}\label{pr:compact}
Let $\sigma$ be a probability, $Uf(x)=e(x)f(x)$ on $L^2(\sigma)$, and take
$c,H$ from Theorem~\ref{th:block} for
$\tau=\sigma+\sigma*\widetilde\sigma$. Put
$$
 K=\bigcup_{\sigma(C)>0,\ C\in\T/H} C .
$$
The vectors $v$ with relatively compact orbit
$\{U^q v:q\in Q_1\}$ are exactly those supported on $K$ modulo $\sigma$.
There is a block sequence $d$ of $b$ along which $U^{d_F}$ converges in
the IP sense strongly to the identity on $L^2(\sigma|_K)$ and weakly to
zero on $L^2(\sigma|_{K^c})$.
\end{proposition}

\begin{proof}
For a coset $C$ of positive mass let $\rho=\sigma|_C/\sigma(C)$.
Then $\rho*\widetilde\rho\ll\tau$ is concentrated on $H$.
Thus $|\widehat\rho(q)|\to1$ uniformly for $q\in Q_m$ as $m\to\infty$.
Since
$$
 \min_{|z|=1}\|e(q\,\cdot)-z\|_{L^2(\rho)}^2=2(1-|\widehat\rho(q)|),
$$
a finite net on the unit circle, multiplied by the finitely many prefix
characters, gives total boundedness on $C$ at any prescribed precision.
Multiplication by bounded functions, approximation in $L^2$ and truncation
to finitely many cosets prove sufficiency.

If a vector with relatively compact orbit has a nonzero component on $K^c$, normalize
that component to $w$ and put $\rho=|w|^2\sigma$. The characters indexed
by $Q_1\cup\{0\}$ then form a totally bounded family in $L^2(\rho)$.
Let $s,t$ be the sums of two independent uniform random subsets of
$c_1,\ldots,c_r$, indexed with multiplicities. As $\rho$ gives zero mass
to every coset,
$$
 \E|\widehat\rho(s-t)|^2
 =\int |A_{1,r}|^2\,d(\rho*\widetilde\rho)\longrightarrow0.
$$
Yet a cover by $M$ balls of radius $1/4$, with overlaps assigned to the
first ball, places both characters in the same ball with probability at
least $1/M$. Their inner product then has real part at least $7/8$,
a contradiction.

For the last assertion take $f_i$ dense in $L^1(\sigma|_{K^c})$ and put
$\mu_i=f_i\sigma|_{K^c}$. For fixed $m$, the average of
$|\widehat\mu_i(a+c_I)|^2$ over $I\subset[m,m+r)$ tends to zero as
$r\to\infty$ uniformly in $a$. Indeed, it is bounded by the integral of
$|A_{m,r}|$ against $|\mu_i|*\widetilde{|\mu_i|}$, which gives $H$ mass
zero. Choose successive nonempty block sums $u_j$ of $c$ so that
$$
  |\widehat\mu_i(a+u_j)|<2^{-j}
  \quad(i\le j,\ a=u_I,\ I\subset\{1,\ldots,j-1\}).
$$
At each step the mean of the sum of the finitely many squares tends to
zero, and the empty subset has probability tending to zero. If $F$ is a nonempty finite set with largest index $j$, choose
$a=u_{F\setminus\{j\}}$. For $i\le j$ this gives
$|\widehat\mu_i(u_F)|<2^{-j}$. Every matrix coefficient on the complement
is an integral against some $f\,d\sigma|_{K^c}$ with $f\in L^1$,
by Cauchy--Schwarz. Approximating $f$ by one $f_i$ bounds the error
uniformly in $F$, hence gives weak IP convergence there.

The vectors $U^{u_1+\cdots+u_k}\ind_K$ have a Cauchy subsequence
with successive differences bounded by $2^{-j}$. Take differences of the
corresponding prefix sums to get $d_j$. Then
$\sum_j\|U^{d_j}\ind_K-\ind_K\|_2<\infty$. The triangle inequality and
approximation by bounded functions prove strong IP convergence on $K$.
Passing to these blocks preserves weak IP convergence on $K^c$.
\end{proof}

\section{The finite-sum test}\label{sec:test}
\subsection{Fourier coefficients and Kazhdan constants}

For $S\subset\Z$ let $\widetilde{\Kaz}(S)$ denote the modified Kazhdan
constant of Badea and Grivaux \cite{BG}. It is the infimum of
$\sup_{q\in S}\|V^qv-v\|$ over unit vectors in unitary representations
of $\Z$ with no eigenvectors. Equivalently one takes the distance from
$e(q\,\cdot)$ to $1$ in $L^2$ over continuous probabilities.

\begin{proposition}\label{pr:fourier}
For a fixed sequence $b$ the following conditions are equivalent.
\begin{enumerate}
\item $b\in\IP$.
\item Some continuous probability $\sigma$ makes
$\{e(q\,\cdot):q\in Q_1\}$ relatively compact in $L^2(\sigma)$.
\item For some continuous probability $\rho$ and some $m$,
$\inf_{q\in Q_m}|\widehat\rho(q)|>0$.
\end{enumerate}
For every finite $S\subset\Z$ and every $m$,
$$
 \widetilde{\Kaz}(Q_m\cup S)=
 \begin{cases}
 0 & \text{if } b\in\IP,\\
 \sqrt{2} & \text{if } b\notin\IP .
 \end{cases}
$$
\end{proposition}

\begin{proof}
Use the spectral characterization of $\IP$ in \cite{AHL} to take a
continuous IP-Dirichlet probability in (i).
Splitting each sum into a finite prefix and a tail proves (ii).
Under (ii), adjoin the finitely many characters from $S$ and choose
a finite measurable partition with conditional expectation $P$ such that
$\|(I-P)e(q\,\cdot)\|_2<\epsilon$ throughout this family.
To do this, approximate a finite net by simple functions and refine their
partitions. For each cell $D$ of positive mass write
$\sigma_D=\sigma|_D/\sigma(D)$. The continuous probability
$\rho=\sum_D\sigma(D)\sigma_D*\widetilde{\sigma_D}$ satisfies
$$
 \widehat\rho(q)=\sum_D\frac{|\int_D e(qx)\,d\sigma(x)|^2}{\sigma(D)}
         =\|Pe(q\,\cdot)\|_2^2\ge1-\epsilon^2.
$$
Here $\rho$ is atomless because each conditional probability is atomless,
and for any $x$ the convolution gives the singleton $\{x\}$ mass zero
by Fubini. The formula gives (iii) for $\epsilon<1$. It also gives
$\sup_{q\in Q_m\cup S}\|e(q\,\cdot)-1\|_{L^2(\rho)}
\le\sqrt2\,\epsilon$ for each $m$, proving the zero case of the constant.

Conversely, given (iii) with lower bound $\delta>0$, apply Theorem~\ref{th:block}
to $\tau=\rho*\widetilde\rho$. For sufficiently large $k$, the frequencies
of $A_{k,r}$ belong to $Q_m\cup\{0\}$. Hence
$$
       \tau(H)=\lim_{k\to\infty}\lim_{r\to\infty}\int A_{k,r}\,d\tau
                         \ge\delta^2.
$$
Normalizing $\tau|_H$ yields a continuous IP-Dirichlet probability, as
required for (i). If (i) fails, the infimum in (iii) is zero for every
continuous probability and every $m$. Thus the supremum of the squared
displacements is at least $2$. Haar measure gives the reverse bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:criterion}]
For a generating subset of $\Z$ the Kazhdan property is equivalent to
positivity of the modified constant by the characterization recalled in
\cite{BG,BGM}. The unitary formulation may be restricted to separable spaces, since the
closed span of the integer translates of a witness is separable and invariant
under the operator and its inverse. Since $1\in Q$, Proposition~\ref{pr:fourier} gives the first
equivalence. It applies to each $Q_m\cup\{1\}$, which still generates
$\Z$. For clarity, the passage from Fourier coefficients to displacements
uses
$$
 \|e(q\,\cdot)-1\|_{L^2(\sigma)}^2
 =2(1-\operatorname{Re}\widehat\sigma(q))
 \le 2|1-\widehat\sigma(q)|,\quad
 |1-\widehat\sigma(q)|\le\|e(q\,\cdot)-1\|_{L^2(\sigma)}
$$
for every probability $\sigma$.

By the spectral theorem $Q$ is non-Kazhdan precisely when for every
$\eta>0$ there is a probability $\sigma$ with $\sigma(\{0\})=0$ and
$$
       \sup_{q\in Q}\int(1-\cos(2\pi qx))\,d\sigma(x)<\eta.
$$
Indeed, a vector in a representation without fixed vectors gives this
measure, and the converse uses multiplication by $e(x)$.
Suppose first that $Q$ is non-Kazhdan. Given $d$, use $\eta=1/(2d)$
and restrict to a compact set
$L_l=\{x:\|x\|\ge1/l\}$ of mass at least $1/2$. After normalization this
gives $M_l(w)\le1/d$ for every $w$.

Conversely, negate (iii). For every integer $d\ge1$ we can fix an
$l\ge3$ for which $M_l(w)\le1/d$ for all admissible $w$.
For a finite $J\subset Q$ consider the convex hull of
$$
       \big\{(1-\cos(2\pi qx))_{q\in J}:x\in L_l\big\}.
$$
It meets $(-\infty,1/d]^J$. Otherwise the compact convex hull and
this closed convex set admit strict separation, with the larger values
on the hull. A negative coordinate in a separating vector would give
unbounded values on the lower orthant. Normalize the resulting nonnegative
vector to have sum one. Its minimum on the hull is strictly greater than
$1/d$, the supremum on the lower orthant. Changing its entries by a
total of $\epsilon$ changes that minimum by at most $2\epsilon$, so
a rational probability still gives $M_l(w)>1/d$, a contradiction. The intersection thus gives a probability
on $L_l$ satisfying the required integral bounds on $J$. Weak compactness
of the probabilities on $L_l$ gives one satisfying all the bounds
simultaneously. Letting $d\to\infty$ proves that $Q$ is non-Kazhdan.
\end{proof}

\subsection{The Borel upper bound}
The restriction of a witness to compact sets away from the trivial
character also occurs in the argument for general Kazhdan sets in
\cite{Omega}, addressing Question~6.4 of \cite{BGM}. We used the
argument above in order to obtain a countable family of finite
inequalities. Its complexity can be read directly in sequence space.

Index weights by finite sets of indices $F$
and one extra symbol for $1$. Equal frequencies can be combined, and any
rational table on the frequencies can be lifted to such a table.
For each fixed index table $w$ let $M_l(w;b)$ denote the minimum
after evaluating the table at $b$. Then
$$
 \IP=\bigcap_{d\ge1}\ \bigcup_{l\ge3}\ \bigcap_w
       \{b\in\Seq:M_l(w;b)\le1/d\}.
$$
Each set in braces is clopen, since the table uses only finitely many
entries of $b$. Thus $\IP\in\PiC$. The sharpness of this bound for
finite sums does not follow from sharpness for arbitrary generating
sets. We prove it below within the class $\Rig$.

\subsection{Changing the realization}

\begin{corollary}\label{cor:ergodic}
An ergodic IP-rigid realization on a nonatomic probability space exists
if and only if $b\in\IP$ or $G_1(b)$ is infinite. If nontrivial finite
ergodic systems are allowed as well, replace the last condition by
$G_1(b)\ne\{0\}$.
\end{corollary}

\begin{proof}
A nonzero continuous spectral component gives a continuous IP-Dirichlet
probability. In the pure point case every eigenvalue angle belongs to
$G_1(b)$ by the pointwise criterion of \cite{AHL}. Ergodicity makes each
eigenspace one-dimensional, so infinitely many are needed on a nonatomic
space. Conversely take a countably infinite subgroup $\Gamma$ of $G_1(b)$
with the discrete topology. On its compact dual, translation by the
character $\gamma\mapsto e(\gamma)$ with Haar measure is ergodic since
only the trivial eigenfunction has eigenvalue one. Haar measure is
nonatomic and the characters span $L^2$. The pointwise criterion on this
basis and approximation give \eqref{eq:ip}. A nonzero finite subgroup gives
the analogous cyclic realization.
\end{proof}

\section{Encoding IP-rigidity by repeated tests}\label{sec:code}
\subsection{The parameter and the fixed tests}

Let $W=\{a\in\N^\N:a_t\to\infty\}$. This is a $\PiC$-complete set, also
used for ordinary rigidity in \cite{BGM}. For completeness, given any
$\bigcap_i\bigcup_l F_{i,l}$ in Baire space with $F_{i,l}$ closed and
increasing in $l$, inspect the length $t$ cylinder of the input.
For $i\le t$ record the least $l\le t$ for which the cylinder meets
$F_{i,l}$, or $t+1$ if there is none. As the cylinder shrinks, no index once excluded can return. A newly
eligible index is at least as large as the previous fallback value.
Thus the record in each row is nondecreasing. If the input belongs
to $F_{i,l}$ then the record is at most $l$ for $t\ge\max(i,l)$.
Conversely a record that stabilizes at $l$ gives points of $F_{i,l}$
in arbitrarily small cylinders about the input, hence membership by
closedness.

Take $a_t$ to be the least $i<t$ whose record changed at time $t$, or
$t$ if there is no such $i$. If all rows stabilize, then for each $M$
none of the first $M$ rows changes at sufficiently late times and
$a_t>M$ eventually. If row $i$ is unbounded, then $a_t\le i$ at
infinitely many of its changes. The first $t$ digits determine $a_t$,
so this is a continuous reduction to $W$. Finally,
$W=\bigcap_M\bigcup_n\bigcap_{t\ge n}\{a:a_t>M\}$ is in $\PiC$.

We first construct a list $(q_k)$ of integers allowing signs and
repetitions. All convergence and summability tests for such a list
refer to its positions. In particular an IP sum uses each position at
most once. A repeated integer thus makes distinct multiples available
in a single IP sum. We will use repeated tests to fill entire intervals
of digits when $a\notin W$. Orthogonal rows of signs will keep the cost
of the fixed tests small on a suitable probability when $a\in W$.

For $s\ge1$ let $v_2(s)$ be the exponent of $2$ in $s$, and put
\begin{equation}\label{eq:parameters}
 \ell_s=2^{v_2(s)},\quad m_s=2^s,\quad P_s=2^{2s},\quad
 R_s=2^{s^2+8s+10},\quad L_s=\frac{R_s}{\ell_s P_s^2}.
\end{equation}
In particular $L_s$ is an integer. Partition $\N$ into consecutive
intervals $J_s$ of lengths $m_s$. Give position $j\in J_s$ the radix
$r_j=R_s$, and let $B_0=1$ and $B_j=r_jB_{j-1}$. Let $D^{(s)}$ be
the Walsh matrix of order $m_s$, with entries $(-1)^{u\cdot v}$ for
$u,v\in\{0,1\}^s$ in lexicographic order. We label its columns by $J_s$.
Both products with its transpose are $m_s I$.

At time $s$ always list the following fixed tests of level $s$.
\begin{enumerate}
\item For each $j\in J_s$ and $1\le h\le P_s$, list $L_s$ copies of
$hB_{j-1}$.
\item For each row $i$, list $R_s/m_s$ copies of
$\sum_{j\in J_s}D^{(s)}_{ij}B_{j-1}$.
\end{enumerate}
For the input $a$ also list, at the first time $t\ge s$ with
$a_t\le\ell_s$, exactly $R_s$ extra copies of $B_{j-1}$ for every
$j\in J_s$. Call this activation of level $s$. If there is no such time,
there are no extra copies. At each time first list the fixed tests and
then the newly activated levels in increasing order, using a fixed order
within each part. A time $t$ can activate only levels $s\le t$. Every level therefore
contributes a fixed finite list at its own time and at most one further
finite list, possibly much later. In particular, after any finite prefix
of times the unused tests from those levels are still finite in number.

\subsection{Passing to a strictly increasing sequence}

Fix $\lambda>1$ and an integer $C>\lambda+1$. For each $k$ choose
$A_k=B_{h_k}$ with $h_k$ strictly increasing, so large that
$$
 A_1>\lambda,\quad A_k>2\max_a|q_k(a)|,\quad
 A_{k+1}>\lambda(C+1)A_k .
$$
The $k$th entry is reached by time $k$ and has only finitely many possible
values. We can therefore make the choices independently of $a$.
Set
\begin{equation}\label{eq:lift}
 b_1=1,\quad b_{2k}=A_k,\quad b_{2k+1}=C A_k+q_k .
\end{equation}
Since $|q_k|<A_k/2$, the ratios at the two types of transitions satisfy
$$
 \frac{b_{2k+1}}{b_{2k}}>C-\tfrac12>\lambda,\quad
 \frac{b_{2k+2}}{b_{2k+1}}>
 \frac{\lambda(C+1)}{C+1/2}>\lambda .
$$
The first ratio is $A_1>\lambda$. For $s\le t$ we have $\ell_s\le t$.
Thus the decisions at time $t$ use only the truncated digits
$\min(a_i,i+1)$ for $i\le t$. Since each time contributes a nonempty
fixed list, the first $k$ output coordinates are determined by the first
$k$ truncated digits. Every choice of these digits is realized.
Consequently the map is continuous and its image is the continuous image
of the compact product $\prod_{t\ge1}\{1,\ldots,t+1\}$.

\begin{lemma}\label{lem:lift}
The passage from $q$ to $b$ preserves the ordinary convergence
$g^{q_k}\to1$ for each element of any topological group. It also
preserves each $G_p$ and the IP-Dirichlet condition for each positive
measure. These conclusions hold for any list containing the fixed tests
as a sublist and lifted by \eqref{eq:lift} with the stated choices of $A_k$.
\end{lemma}

\begin{proof}
Each $A_k$ has a distinct representative position in the fixed tests,
namely one copy of $B_{h_k}$ at position $j=h_k+1$ in the radix expansion.
The representative positions escape each finite prefix of the list.
If $g^{q_k}\to1$, the representative positions give $g^{A_k}\to1$.
The product $(g^{A_k})^C g^{q_k}$ then converges to one.
Conversely $g^{q_k}=g^{b_{2k+1}}(g^{b_{2k}})^{-C}$.
Only powers of the same group element enter, so commutativity of the
ambient group is unnecessary. For summability also use
$(u+v)^p\le\max(1,2^{p-1})(u^p+v^p)$ for $u,v\ge0$.

For a measure $\nu$ put $D(n)=\|e(n\,\cdot)-1\|_{L^2(\nu)}$.
Then $D(n+n')\le D(n)+D(n')$ and $D(-n)=D(n)$.
For a tail sum of $q_k$ use the difference of the corresponding odd sum
and $C$ times the even sum. Conversely, a tail sum of $b$ is of the form
$$
   \sum_{k\in I}A_k+C\sum_{k\in J}A_k+\sum_{k\in J}q_k .
$$
Each sum separately uses distinct positions in the tail of $q$.
The three index sets in the list may overlap across sums, since the
triangle inequality is applied before using the IP bound.
\end{proof}

The extra copies have no effect on ordinary convergence. For a fixed
input, every finite collection of levels is exhausted after finitely many
times, and each extra term already occurs among the fixed tests. This
proves Theorem~\ref{th:fixed}\textup{(i)}. In particular we may take
$g$ to be multiplication by $e(x)$ in the unitary group of $L^2(\nu)$
with its strong operator topology. Convergence on the constant function
$1$ is equivalent to strong convergence here by bounded approximation.

\subsection{How the parameter decides IP-rigidity}

\begin{proposition}\label{pr:reduction}
The sequence in \eqref{eq:lift} belongs to $\IP$ if and only if $a\in W$.
\end{proposition}

\begin{proof}
First suppose $a_t\le D$ infinitely often, for an integer $D\ge1$.
Every level with $\ell_s\ge D$ is activated. At each position $j$ of
such a level the extra copies alone realize every digit
$0\le h<R_s$ as the coefficient of $B_{j-1}$. If $\ell_s<D$, the
fixed tests of type (i) realize all integer coefficients from zero to
$$
             L_sP_s(P_s+1)/2\ \ge\ R_s/(2D).
$$
Indeed, the subset sums of $1,\ldots,P_s$ fill their entire interval,
and we have $L_s$ copies of this list. At most $2D$ separate subset sums
therefore suffice for any digit in this case as well.

In any prescribed tail of $q$, take $j_0$ at the start of a level so far
out that all the tests at that and later levels occur in the tail.
Every positive multiple of $B_{j_0-1}$ has a finite mixed radix expansion
starting at $j_0$. Combine the digit representations across positions,
using disjoint indices for distinct positions within each of the $2D$
sums. Indices may be reused between separate sums. If a continuous
IP-Dirichlet probability existed, take the tail with $L^2$ displacement
less than $1/(4D)$ for every subset sum. All positive multiples of $B_{j_0-1}$ would then have displacement
at most $1/2$. Writing $B=B_{j_0-1}$, we would have
$\operatorname{Re}\widehat\nu(hB)\ge 1-(1/2)^2/2=7/8$ for every $h\ge1$.
But
$$
 \frac1M\sum_{h=1}^M\widehat\nu(hB)
 =\int_{\T}\frac1M\sum_{h=1}^M e(hBx)\,d\nu(x)
 \longrightarrow \nu(\{x:Bx=0\})=0.
$$
The averages inside the integral are bounded by one and tend to zero off
the finite kernel of multiplication by $B$. This proves the contradiction.

Now let $a\in W$. For each $l\ge1$ choose successively larger levels
$s_l$ with $\ell_{s_l}=2^l$ and $a_t>2^l$ for all $t\ge s_l$.
There are infinitely many $s=2^l(2k+1)$ for every $l$, so the
conditions on $s_l$ are compatible. Since a test of level $s_l$ can
first be activated at time $s_l$, these levels are never activated.
Independently in each selected level
$s$ choose a position $j_s$ uniformly from $J_s$, and let $\nu$ be the law
on $\T$ of
\begin{equation}\label{eq:random}
                      X=\sum_{s\ \mathrm{selected}}1/B_{j_s}.
\end{equation}
The digits are confined to $0,1$ in radices greater than $2$, so distinct
choices give distinct points. The infinite product of the maximal point
masses is zero and $\nu$ is continuous.

For $j\in J_s$ we have modulo one
$$
 B_{j-1}X=\frac{\ind_{\{j=j_s\}}}{R_s}+u_j,
                 \quad 0\le u_j\le 2/R_s^2,
$$
where the indicator vanishes at unselected levels. The bound follows by
summing a geometric series since the radices are nondecreasing.
In a subset sum the total absolute coefficient at each $j$ is at most
$3R_s$. In fact the tests of type (i) contribute at most $R_s/\ell_s$,
the rows at most $R_s$ and the extra copies at most $R_s$.
Thus the remainders cost at most $6m_s/R_s$ per level.

The leading digit is present only on selected levels. The first type
costs at most $1/\ell_s$ and there are no extra copies. If $v_i$ copies
of row $i$ occur in the given sum, then $0\le v_i\le R_s/m_s$ and
orthogonality gives
\begin{equation}\label{eq:walsh}
 \frac1{m_sR_s^2}\sum_{j\in J_s}
      \left|\sum_i v_iD^{(s)}_{ij}\right|^2
             =\frac{\sum_i v_i^2}{R_s^2}\le\frac1{m_s}.
\end{equation}
The numbers $v_i$ count the occurrences in a fixed subset of tests.
We first average over the position $j_s$ and only then take the supremum
over subsets. For this reason \eqref{eq:walsh} gives the required bound
even if some individual columns have much larger sums.
By the triangle inequality the $L^2$ displacement is bounded by $2\pi$
times the sum, over the levels involved, of
$$
      6m_s/R_s+\ind_{\{s\ \mathrm{selected}\}}
                           (1/\ell_s+1/\sqrt{m_s}).
$$
These bounds are summable. Every finite set of levels eventually
disappears from the tail, so the IP-Dirichlet condition follows.
Lemma~\ref{lem:lift} proves the proposition in both directions.
\end{proof}

\section{The common summability groups}\label{sec:groups}
\subsection{Independence of the parameter}

By Lemma~\ref{lem:lift} we can work with the auxiliary list. Let
$\theta_j\in[-1/2,1/2)$ represent $B_{j-1}x$ modulo one. If $x$ returns
along the fixed tests, then
\begin{equation}\label{eq:small}
                \max_{j\in J_s}P_s|\theta_j|\longrightarrow0 .
\end{equation}
Indeed, if $\|h\theta_j\|\le\epsilon<1/4$ for all $1\le h\le P_s$,
the successive shortest representatives differ by $\theta_j$, since
their difference has modulus at most $2\epsilon<1/2$.
This proves \eqref{eq:small} and shows that the extra copies tend to
zero modulo one.

For $1<p<\infty$, membership in $G_p$ for the fixed tests implies
\eqref{eq:small}. Summing $h^p$ up to $P_s$ gives a lower bound
for the sum of the $p$th powers of the distances from the tests of
type (i) at every sufficiently high level,
\begin{equation}\label{eq:cost}
         c_p\frac{R_sP_s^{p-1}}{\ell_s}
                      \sum_{j\in J_s}|\theta_j|^p .
\end{equation}
Since $P_s^{p-1}/\ell_s\to\infty$, this controls the extra copies
whether or not the level is activated.

For $p=1$ use the rows instead. By \eqref{eq:small} and $m_s/P_s\to0$,
the row sums of $\theta=(\theta_j)_{j\in J_s}$ already lie in
$(-1/2,1/2)$ at high levels. Walsh inversion gives for every $j\in J_s$
$$
       R_s|\theta_j|\le (R_s/m_s)\sum_i|(D^{(s)}\theta)_i|.
$$
The right hand sides are summable over $s$ when $x\in G_1$ for the fixed
tests. Hence $r_j|\theta_j|\to0$. Since $r_j\theta_j-\theta_{j+1}$
is an integer it eventually vanishes. Iteration forces every sufficiently
late $\theta_j$ to vanish. Thus $x$ is dyadic. Every dyadic point has
only finitely many nonzero distances for each list. The conclusion
extends to $0<p<1$ by $G_p\subset G_1$.

\subsection{Dimensions}

Fix $1<p<\infty$ and put $\alpha=1-1/p$.
For any $x\in G_p$ the cost in \eqref{eq:cost} is at most one
for all sufficiently large $s$. Since $P_s^{p-1}/\ell_s\ge1$ eventually,
this gives $|\theta_j|\le C_p r_j^{-1/p}$ beyond a cutoff depending on $x$,
with $C_p$ independent of the cutoff.
Fix the cutoff and use the signed digits
$k_j=r_j\theta_j-\theta_{j+1}$. There are at most $C'_p r_j^\alpha$
choices at each subsequent position. Fixing the first $J$ digits
specifies an arc of length at most $1/B_J$, since
$$
           \theta_1=\sum_{j=1}^J k_j/B_j+\theta_{J+1}/B_J .
$$
We have $J=o(\log B_J)$ and $\log B_{J+1}/\log B_J\to1$.
In fact a position at level $s$ has $\log r_j=O(s^2)$ whereas the
preceding level contributes at least a constant times $2^{s-1}(s-1)^2$
to the logarithm of the product. Hence the logarithm of the number of prefix arcs is at most
$\alpha\log B_J+O_p(J)+O_{\rm cutoff}(1)$. For radii between
$1/B_{J+1}$ and $1/B_J$, use the finer cover and divide its logarithmic
size by $\log B_J$. The resulting upper box dimension at any fixed
cutoff is at most $\alpha$. Countable stability of packing dimension
then gives the upper bound on the union over cutoffs.

For the lower bound let $1<p\le\infty$ and $\alpha=1-1/p$.
Choose independent uniform digits
\begin{equation}\label{eq:cantor}
  0\le d_j\le\lfloor r_j^\alpha 2^{-6s}\rfloor
       \quad(j\in J_s),\quad X_p=\sum_j d_j/B_j .
\end{equation}
The allowed expansions form a Cantor set. The tails after each digit
are strictly smaller than one unit of that digit, and the number of
choices tends to infinity. By monotonicity of the radices,
$|\theta_j|\le 2\cdot 2^{-6s}R_s^{-1/p}$ on this set. For finite $p$
the total contribution of level $s$ to the $p$th power sum is bounded by
$$
 C_p m_s R_s (2^{-6s}R_s^{-1/p})^p
                    (P_s^{p-1}+1+m_s^{p-1}).
$$
The three terms bound type (i), all extra copies, and the $R_s$
row tests of length $m_s$, respectively. The series converges by
\eqref{eq:parameters}. For $p=\infty$ the distances at level $s$ are
at most $2(P_s+m_s)2^{-6s}$. For each input the level index tends to infinity along the list,
because each level contributes finitely often. The bound is independent
of the digits of $x$. Thus convergence is uniform on the same Cantor set
$E$ given by \eqref{eq:cantor} for $p=\infty$. Formula \eqref{eq:lift}
preserves this uniformity. The stage at which a given accuracy is
reached may depend on the input.

For the number $N_J$ of prefixes of length $J$ we have
$\log_2 N_J\ge \alpha\log_2 B_J-\sum_{j\le J}6s(j)$, where $j\in J_{s(j)}$.
The error is $o(\log B_J)$ since $s/\log_2 R_s\to0$.
An arc of length $1/B_J$ meets at most three prefix intervals of that
level. For $1/B_{J+1}\le h<1/B_J$, their equal masses and
$\log B_{J+1}/\log B_J\to1$ bound the mass of every arc of length $h$
by $C_\beta h^\beta$ for any $0<\beta<\alpha$. Covering the set by arcs
gives Hausdorff dimension at least $\alpha$. For $p=\infty$ the upper
bound is the dimension of the circle.

\begin{proof}[Completion of the proof of Theorem~\ref{th:fixed}]
Take $\mathcal K$ to be the image of \eqref{eq:lift}. The continuous law
of $X_\infty$ witnesses ordinary rigidity for each member.
Proposition~\ref{pr:reduction} gives the continuous reduction of $W$
and Section~\ref{sec:test} gives the upper bound. Taking complements
inside $\Rig$ gives the relative assertion. The group and dimension
statements follow from the preceding estimates.
\end{proof}

\section{Separating ordinary and IP-rigidity}\label{sec:joint}

\begin{proof}[Proof of Theorem~\ref{th:joint}]
The upper bound follows from $\Rig\in\PiC$ \cite[Proposition~4.10]{BGM} and
Theorem~\ref{th:criterion}. We construct a continuous map of two independent
parameters $c,a\in\N^\N$ such that
\begin{equation}\label{eq:pair}
    b(c,a)\in\Rig\ \Longleftrightarrow\ c\in W,\quad
    b(c,a)\in\IP\ \Longleftrightarrow\ c\in W\ \text{and}\ a\in W .
\end{equation}
Here $c$ denotes a parameter, independent of the block notation of
Section~\ref{sec:block}.

Use $a$ as in Section~\ref{sec:code}. Define
$$
 d_t=\min(c_t,t),\quad u_t=\max\big(\{i<t:d_i<d_t\}\cup\{0\}\big),
 \quad H(0)=0,\quad H(t)=\max J_{2^t}\quad(t\ge1).
$$
The purpose of $u_t$ is to repeat a fixed index infinitely often when
$d_t$ returns to a finite lower limit, while leaving arbitrarily late
levels untouched when $d_t$ tends to infinity.
At the end of time $2^t$ in the auxiliary list insert one further test
$z_t=B_{H(u_t)}$. Apply \eqref{eq:lift} to the enlarged list with the
maxima taken over both parameters. Only finitely many choices occur at
each time. The image is again compact by using the finite coordinates
$d_t$ and $\min(a_t,t+1)$.

If $c\notin W$, put $D=\liminf_t d_t<\infty$. Along all sufficiently
late occurrences of $d_t=D$, the last index with a strictly smaller
value is constant, taking the value zero if there is no such index.
Thus a fixed positive test $z$ recurs infinitely often. Any ordinary
Dirichlet probability for the list is supported on $\{x:zx=0\}$, a finite
set. Lemma~\ref{lem:lift} rules out ordinary rigidity in $\Rig$.

If $c\in W$, then $u_t\to\infty$ since every fixed $d_i$ is eventually
strictly less than $d_t$. The new tests are individual radix products
whose indices tend to infinity. The uniform ordinary return on $E$ from
Section~\ref{sec:groups} is preserved. If $a\notin W$ the old sublist
already prevents a continuous IP-Dirichlet probability.

It remains to consider $c,a\in W$. There are arbitrarily large $t$ such
that $d_i>d_t$ for all $i>t$. Indeed, use the last occurrence of the
minimum in any tail. Select increasing such $t_l\ge l+2$ so large that
$a_i>2^l$ whenever $i>2^{t_l-1}$. Put
$$
                     s_l=2^{t_l-1}+2^l.
$$
Then $2^{t_l-1}<s_l<2^{t_l}$ and $\ell_{s_l}=2^l$. These unactivated
levels give the continuous law in \eqref{eq:random} for the old sublist.
If $i>t_l$, then $d_i>d_{t_l}$ gives $u_i\ge t_l$.
Thus $H(u_i)\ge\max J_{2^{t_l}}>j_{s_l}$ and $B_{j_{s_l}}$ divides $z_i$.
If $i\le t_l$, then $u_i<t_l$ and
$H(u_i)\le\max J_{2^{t_l-1}}<\min J_{s_l}$. The last factor in
$B_{j_{s_l}}$ is $R_{s_l}$, giving $z_i/B_{j_{s_l}}\le1/R_{s_l}$. Consequently for every choice of the
random positions,
$$
         \sum_{i\ge n}\|z_i X\|
              \le \sum_{l:\ t_l\ge n}\frac{t_l}{R_{s_l}}
              \longrightarrow0 .
$$
Indeed $t_l\le s_l$ and the levels increase strictly. This controls all
tail sums of the inserted tests. Splitting a sum into old and inserted
terms and applying Lemma~\ref{lem:lift} proves \eqref{eq:pair}.

Let $A,B\subseteq\N^\N$ be arbitrary $\PiC$ sets. Take continuous
maps $c,a$ reducing $A,B$ to $W$, respectively. By \eqref{eq:pair}
the preimage of $\Rig$ under $x\mapsto b(c(x),a(x))$ is $A$, and that
of $\IP$ is $A\cap B$. The preimage of $\Rig\setminus\IP$ is therefore
$A\setminus B$, with no inclusion hypothesis on the original sets.
The entire range lies in the compact image constructed above.
\end{proof}

\begin{proposition}\label{pr:boundary}
Fix $a$ in the two-parameter construction. All $b(c,a)$ with $c\in W$
have the same ordinary rigidity measures. Nevertheless, for every finite
$p>0$,
$$
             \bigcap_{c\in W} G_p(b(c,a))=\Z[1/2]/\Z .
$$
For $c_t=t$ the groups are exactly those of Theorem~\ref{th:fixed}.
\end{proposition}

\begin{proof}
For $c\in W$ the new tests escape each finite set of radix products,
so they preserve ordinary convergence and vanish eventually at dyadic
points. If $c_t=t$, then $u_t=t-1$ and the new tests have distinct
representatives in the fixed list. Thus they preserve each $G_p$.

Conversely fix a nondyadic $x$. Starting with $n_0=0$, set $c_t=k$ for
$n_{k-1}<t\le n_k$, choosing the new endpoint at each step. On this
interval $d_t=k$ and $u_t=n_{k-1}$. The distance
$\delta_k=\|B_{H(n_{k-1})}x\|$ is positive since the radix products are
powers of two. Choose $n_k-n_{k-1}\ge\delta_k^{-k}$. For every fixed
finite $p$ and every $k\ge p$ the inserted tests in this interval alone
have total $p$th power cost at least one. Lemma~\ref{lem:lift} gives
the asserted intersection.
\end{proof}

\Needspace{9\baselineskip}
\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.


\begin{thebibliography}{99}
\small
\bibitem{AHL} J. Aaronson, M. Hosseini and M. Lema\'nczyk, IP-rigidity and eigenvalue
groups, Ergodic Theory Dynam. Systems {\bf 34} (2014), 1057--1076.

\vspace{-0.3cm}
\bibitem{BG} C. Badea and S. Grivaux, Kazhdan constants, continuous probability measures
with large Fourier coefficients and rigidity sequences, Comment. Math. Helv.
{\bf 95} (2020), 99--127.

\vspace{-0.3cm}
\bibitem{BGM} C. Badea, S. Grivaux and \'E. Matheron, Rigidity sequences, Kazhdan sets
and group topologies on the integers, J. Anal. Math. {\bf 143} (2021), 313--347.

\vspace{-0.3cm}
\bibitem{BJLR} V. Bergelson, A. del Junco, M. Lema\'nczyk and J. Rosenblatt,
Rigidity and non-recurrence along sequences, Ergodic Theory Dynam. Systems
{\bf 34} (2014), 1464--1502.

\vspace{-0.3cm}
\bibitem{Gri} S. Grivaux, IP-Dirichlet measures and IP-rigid dynamical systems:
an approach via generalized Riesz products, Studia Math. {\bf 215} (2013), 237--259.

\vspace{-0.3cm}
\bibitem{Kec} A.~S. Kechris, {\it Classical Descriptive Set Theory},
Graduate Texts in Mathematics, vol.~156, Springer-Verlag, New York, 1995.

\vspace{-0.3cm}
\bibitem{Omega} The Omega Institute, Borel complexity of Kazhdan subsets,
\textit{trureturing}, Library/Topology, online note. See also AlyciaBHZ,
Sharp Borel complexity of Kazhdan sets and countable-group upper bound,
trureturing-requests, GitHub issue no.~1075, 1 December 2026.
\end{thebibliography}
\end{document}